\documentclass[11pt]{amsart}
\usepackage{amssymb}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Sym}{\mathfrak{S}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\hull}{\operatorname{hull}}
\newcommand{\tw}{W_{\bowtie}}
\newcommand{\authorname}{Giulio Chessa}

\title[The price of a hidden permutation]{The price of a hidden permutation}
\author{\authorname}
\thanks{ORCID: \href{https://orcid.org/0009-0001-0930-4719}{0009-0001-0930-4719}}
\date{December 15, 2026}

\begin{document}

\begin{abstract}
A word, a permutation and the permuted word are placed on finitely many
sites, each label possibly copied on several sites. We determine the
value of this tensor at points of Strassen's asymptotic spectrum in two
situations. If the permutation is held at one site, every spectral point
over every field gives, up to $O(\log n)$, the value of two shared labels
meeting at that site; the proof consists of two explicit restrictions with
integer coefficients and uses standard polytabloids. If the permutation is
copied on an arbitrary set of sites, the controller, every upper quantum
functional of a non-crossing family of cuts, in the sense of Christandl,
Vrana and Zuiddam, gives, after the price of the controller is subtracted
and up to $O(\log n)$, the length spanned by the data and the output in two
copies of the tree that realizes the functional, glued along the hull of
the controller. In both situations the wire from the data to the output
must touch the hull of the controller. In the Euclidean plane the
corresponding statement is the reflection formula in OpenAI's manuscript on
the extended Riemann hypothesis, which treats a controller on and below a
line and data and output above the part of the controller on that line.
We take the results of the reflection section of that manuscript as given,
in the generality in which its proofs establish them, that is for every
price with the defining properties used there. We then prove the statement
for every finite controller and every pair of points of the plane: the
price per lane of the hidden permutation, after the price of the controller
is subtracted, tends to the length of the shortest path from the data to
the output through the convex hull of the controller. The proof compares the
controller with a larger one, placed along the tangent at the optimal point
of the hull to the ellipse with foci at the data and at the output. The
same comparison removes the horizontal extent of the controller from the
hypotheses of the mirror bound of that manuscript.
\end{abstract}

\maketitle

\section{Introduction}

In December 2026 OpenAI released a manuscript presenting a proof of the
Riemann hypothesis for all Dedekind zeta functions \cite{OAR}, together
with a formalization in Lean. The public checks of the formalization pass;
whether the formal statements express everything claimed in the manuscript
is a separate question \cite{Sut}. The lower bound of \cite{OAR} uses the \emph{prices} of
\cite{OAE}: scaled logarithms of points of Strassen's asymptotic spectrum
of tensors \cite{Str}, attached to tensors whose indices are placed at
points of a Euclidean space. One step, called reflection by a controlled
permutation, concerns the following tensor. A word $Y$ of $n$ letters is
held at some points, a permutation $\pi$ of the $n$ positions is held at
other points, and the permuted word $\pi Y$ is revealed at a further point.
For a permutation held on and below a line and points above it, the
manuscript shows that the price of the permuted copy is the one it would
have at the mirror image of that point across the line.

This note studies that tensor on its own, at arbitrary spectral points.
Sites are abstract; no geometry is assumed.

\subsection*{Results}
Let $q\ge 2$ and $n\ge 1$. The symmetric group $\Sym_n$ acts on words
$Y\in[q]^n$ by $(\pi Y)_{\pi(i)}=Y_i$. On a finite set $P$ of sites, let
every site hold some of the three labels $Y$, $\pi$, $\pi Y$, each label
being held somewhere, and let $T_n$ be the sum over all $(\pi,Y)$ of the
corresponding product of basis vectors (Definition~\ref{def:tensor}). Write
$A$, $C$, $B$ for the sets of sites holding $Y$, $\pi$, $\pi Y$. We call
$C$ the \emph{controller}. A spectral point $F$ assigns to a label of
dimension $D$ copied on a set $X$ of sites the value $D^{W(X)}$, and
$W(X)$ is the \emph{width} of $X$; for two sites it is their distance
$d(i,j)$.

\begin{theorem}[one-point controller]\label{thm:one}
Let $C=\{s\}$, where $s$ holds only the permutation. Over every field and
for every spectral point $F$ on $P$,
\begin{align*}
 \bigl(W(A\cup s)+W(B\cup s)\bigr)\log d_n&\le\log F(T_n)\\
 &\le\bigl(W(A\cup s)+W(B\cup s)\bigr)\,n\log q ,
\end{align*}
where $d_n\ge q^n/(n+1)^{(q-1)(q+2)/2}$ is the largest number of standard
Young tableaux of a shape with $n$ boxes and at most $q$ rows. In
particular, for one data site $K$, one output site $V$ and fixed $q$,
\[
 \log F(T_n)=\bigl(d(s,K)+d(s,V)\bigr)\,n\log q-O(\log n).
\]
\end{theorem}

Thus hiding the permutation at $s$ replaces a wire from $K$ to $V$ by two
wires through $s$. Theorem~\ref{thm:one} uses no semisimplicity: it is
proved by exhibiting, with integer coefficients, two shared labels inside
$T_n$ and $T_n$ inside two shared labels. In characteristic zero the
decomposition of $T_n$ is exact (Proposition~\ref{thm:exact}).

The spectral points known explicitly are the support functionals of
Strassen and the quantum functionals of Christandl, Vrana and Zuiddam
\cite{CVZ}, which coincide \cite{SDW}, and their extensions to families
of cuts \cite{CVZ,BCFLN,VZ}. For a non-crossing family the upper quantum
functional is a spectral point \cite{VZ}, and it is realized by a tree.
For these points the controller may be any set.

\begin{theorem}[tree prices]\label{thm:tree}
Over $\C$, let $F$ be the upper quantum functional of a non-crossing family
of cuts of $P$ with weights $\theta$, and let $\mathcal T$ be the tree that
realizes it. Then
\[
 \Bigl|\log F(T_n)-W(C)\log n!-\tw\,n\log q\Bigr|\ \le\ (q^2-1)\log(n+1),
\]
where $W(C)$ is the length of the hull of the controller, that is of the
subtree spanned by $C$, and $\tw$ is the length spanned by the data sites
on one copy of $\mathcal T$ and the output sites on a second copy, the two
copies being glued along the hull of the controller. For one data site $K$
and one output site $V$,
\[
 \tw=\min_{h\in\hull(C)}\bigl(d(K,h)+d(h,V)\bigr).
\]
\end{theorem}

For one data site and one output site, Theorems \ref{thm:one} and
\ref{thm:tree} are instances of one principle. It concerns the price per
lane, in units of $\log q$, after the price $W(C)\log n!$ of the controller
is subtracted, and in these two theorems it holds up to $O((\log n)/n)$.

\begin{quote}
\emph{The price of a hidden permutation is the length of the shortest path
from the data to the output that touches the hull of its controller,
measured in the space that realizes the price.}
\end{quote}

We prove this principle in these two cases and, given \cite{OAR}, in the
Euclidean plane, where we obtain the limit of the price per lane without a
rate (Theorem~\ref{thm:plane} below). In general it is a conjecture
(Section~\ref{sec:open}).

In OpenAI's manuscript the space is the Euclidean plane, the controller
lies on and below a line, and the data and the output lie above the part of
the controller on that line. The shortest path through the hull is then the
distance to the mirror image, and the statement is the reflection formula
of \cite{OAR}. Section~\ref{sec:euclid} compares the three cases. The same
three distances can be realized in a tripod and in the plane, and the two
realizations give the hidden permutation different values
(Table~\ref{tab:tripod}). Given \cite{OAR}, this is an explicit family on
which a Euclidean price over $\F_q$ and a quantum functional over $\C$ with
equal set weights take different values. That Euclidean spectral points and
quantum functionals with equal set weights can differ on general tensors
was observed by Zhou \cite{Zhou}.

Finally we prove the principle in the plane for every finite controller of
positive diameter and every pair of points. We take as given the statements
of the reflection section of \cite{OAR} and its lemma ``Reveal'', for
every price with the defining properties that \cite{OAR} uses, a
\emph{geometric tensor functional} over $\F_q$; Section~\ref{sec:euclid}
lists these properties and the statements, and explains why this is the
generality of the proofs of \cite{OAR}. The price $J$ of \cite{OAR} is of
this kind.

\begin{theorem}[the principle in the plane; conditional on \cite{OAR}]\label{thm:plane}
Let $J$ be a geometric tensor functional over $\F_q$ and assume the
statements \emph{(O1)}--\emph{(O5)} of Section~\ref{sec:euclid} for every
such functional. Let the controller
$S$ be any finite set of points of the plane of positive diameter, with
convex hull $H$, and let $K$, $V$ be any two points of the plane. Let $E$
be a wire of dimension $D$ from $K$ on the first page to $V$ on the second
page, and let $t(E)$ be its normalized price per lane, that is the limit of
$(J(\mathcal T_n(E))-W(S)\log n!)/n$ for the twist $\mathcal T_n(E)$
(Section~\ref{sec:euclid}). Then
\[
 t(E)\ =\ \min_{h\in H}\bigl(|K-h|+|h-V|\bigr)\,\log D .
\]
\end{theorem}

For the tensor $T_n$ of Definition~\ref{def:tensor} with alphabet $[D]$,
the word at $K$, the permutation on $S$ and the permuted word at $V$, this
says that $J(T_n)=W(S)\log n!+\delta(K,V)\,n\log D+o(n)$, where
$\delta(K,V)$ is the minimum in the theorem. For a controller that is a
single point the same formula, with $O(\log n)$ in the place of $o(n)$,
is Theorem~\ref{thm:one} and needs nothing from \cite{OAR}. In \cite{OAR}
the formula is proved when $S$ lies on and
below a line and $K$, $V$ lie above the part of $S$ on the line. The proof
of Theorem~\ref{thm:plane} is short. Copying the permutation to further
points cannot increase the normalized price, so the price for $S$ is at
least the price for any larger controller. We enlarge $S$ along the line
that is tangent, at the optimal point $h$ of $H$, to the ellipse through
$h$ with foci $K$ and $V$. The hull $H$ lies on one side of this line, and
by the reflection property of the ellipse the mirror image of $V$ in the
line is at distance $|K-h|+|h-V|$ from $K$. The formula of \cite{OAR} for
the larger controller then gives the lower bound.

The same comparison gives three further statements: among all families of
matrices selected by a label copied on the controller, the hidden
permutations of the lanes of a wire have asymptotically the largest
normalized price (Corollary~\ref{cor:matrices}); the reflection formula of
\cite{OAR} for shared labels holds without the strip, whenever the
reflected hull meets the line inside $H$ (Proposition~\ref{prop:diag}); and
the lower bound of the mirror bound of \cite{OAR} holds for every
controller in the closed lower half-plane, whatever its horizontal extent
(Remark~\ref{rem:mirror}). For shared labels in general position the value
is not determined; Example~\ref{ex:label} gives the two bounds we have.

Section~\ref{sec:euclid} also contains a direct construction for the case
in which $K$ and $V$ have the same nearest point of $H$
(Proposition~\ref{prop:two}). It does not use the unfolding of the two
pages of \cite{OAR}.

\subsection*{Related work}
The asymptotic spectrum was introduced by Strassen \cite{Str}. Edge support
functionals are spectral points over every field \cite{ALP}. Vrana and
Zuiddam \cite{VZ} prove that the upper quantum functionals of non-crossing
families are spectral points and characterize them as the largest spectral
points below weighted products of flattening ranks; we use this in
Section~\ref{sec:tree}. That the known explicit families give exactly tree
metrics on wires, and that Euclidean spectral points lie outside their
closure, is Theorem~A of \cite{Ald}. Zhou \cite{Zhou} develops the geometry
of spectral prices systematically and asks which structural classes of
tensors admit exact formulas for their exponents. For the tensors $T_n$ the
value per lane is determined, up to an additive $O((\log n)/n)$, at every
upper quantum functional of a non-crossing family, and at every spectral
point when the controller is one site. The decomposition of the structure
tensor of a group algebra into matrix multiplication tensors is classical.
Proposition~\ref{thm:exact} is a direct consequence of it and is included
for the entanglement reading; the characteristic-zero formula for three
sites already appears in an earlier public note of the author
\cite{Notes}. We searched in good faith and did not find Theorems
\ref{thm:one} and \ref{thm:tree} in the literature; the search was not
exhaustive.

\subsection*{Verification and use of AI}
The statements of Sections \ref{sec:one}--\ref{sec:tree} are accompanied by
scripts; Section~\ref{sec:checks} says exactly what they check. The
mathematics and the text were produced in a dialogue with Claude
(Anthropic). A draft was then reviewed with a second model, Kimi K3.1 Pro
(Moonshot AI), whose remarks led to corrections, in particular to the
description of the configurations that were open at that stage.
Theorem~\ref{thm:plane} was found afterwards, in the same dialogue with
Claude. A separate instance
of Claude, given the text and \cite{OAR}, refereed the section that
contains it; its remarks led to corrections, in particular to the statement
of what is assumed from \cite{OAR}. The corrected section was then refereed
by the second model, given the same text and the relevant parts of
\cite{OAR}; it reported no error. The deduction of Theorem~\ref{thm:plane}
from the statements taken from \cite{OAR} has been verified in Lean
(Section~\ref{sec:checks}). The author directed
the work and takes responsibility for it. No human expert has checked it.
The results of Section~\ref{sec:euclid} depend on our reading of \cite{OAR}
and should be regarded as conditional in that sense as well.

\section{Setting}

\subsection{Tensors on sites and spectral points}
Let $k$ be a field and $P$ a finite set of sites, $|P|\ge 2$. A tensor on
$P$ is an element of $\bigotimes_{p\in P}V_p$ for finite-dimensional
$k$-vector spaces $V_p$. A tensor $T'$ is a \emph{restriction} of $T$,
written $T'\le T$, if $T'=(\bigotimes_p\alpha_p)T$ for linear maps
$\alpha_p$. Tensor products and direct sums are taken site by site. A
\emph{spectral point} is a map $F$ from tensors on $P$ to $\R_{\ge0}$ that
is monotone under restriction, multiplicative under tensor product,
additive under direct sum, and takes the value $r$ on the unit tensor
$\sum_{j=1}^r\bigotimes_{p}e_j$ \cite{Str}.

For a nonempty $X\subseteq P$ and $D\ge1$ let
$\Delta_X(D)=\sum_{j=1}^D\bigotimes_{p\in X}e_j$, with a one-dimensional
factor at the sites outside $X$. We call it a \emph{diagonal}, and a
\emph{wire} if $|X|=2$. The function $D\mapsto F(\Delta_X(D))$ is
multiplicative and nondecreasing, hence equal to $D^{W(X)}$ for a real
number $W(X)=W_F(X)\in[0,1]$, the \emph{width} of $X$. A singleton has
width zero. We write $d(i,j)=W(\{i,j\})$.

\subsection{The tensor}

\begin{definition}\label{def:tensor}
A \emph{role assignment} gives every site $p$ a subset $\rho(p)$ of the
three labels $\{Y,\pi,b\}$, each label being assigned to at least one site.
For $(\pi,Y)\in\Sym_n\times[q]^n$ let $\ell_p(\pi,Y)$ be the tuple of the
values of the labels in $\rho(p)$, where $b=\pi Y$. Let $V_p$ have a basis
indexed by the possible values of $\ell_p$. Then
\[
 T_n=\sum_{\pi\in\Sym_n}\ \sum_{Y\in[q]^n}\ \bigotimes_{p\in P}
 e_{\ell_p(\pi,Y)} .
\]
We write $A$, $C$, $B$ for the sets of sites whose roles contain $Y$,
$\pi$, $b$, and call $C$ the controller.
\end{definition}

With three sites $K$, $s$, $V$ holding $Y$, $\pi$, $b$ respectively,
$T_n=\sum_{\pi,Y}e_Y\otimes e_\pi\otimes e_{\pi Y}$ is the structure tensor
of the action of $\Sym_n$ on words.

\section{A one-point controller}\label{sec:one}

Throughout this section $C=\{s\}$, the site $s$ holds only $\pi$, and $A$,
$B$ are nonempty subsets of $P\setminus\{s\}$, possibly overlapping. We
write $A\cup s$ for $A\cup\{s\}$.

\subsection{Tableaux}
We recall standard facts; see \cite[\S\S 4, 8]{James} and
\cite[Sections 2.3--2.5]{Sagan}. Let $\lambda$ be a partition of $n$ with at
most $q$ rows. A tableau of shape $\lambda$ is a bijective filling of the
diagram by $1,\dots,n$; it is standard if rows and columns increase. The
group $\Sym_n$ acts on tableaux through the entries. The \emph{tabloid}
$\{t\}$ of a tableau $t$ is its class under permutations of the entries
within rows. We identify $\{t\}$ with the word in $[q]^n$ whose letter at
position $x$ is the row of $x$ in $t$; then $\pi\{t\}=\{\pi t\}$ is the
action on words. Let $C_t$ be the column group of $t$ and
\[
 \kappa_t=\sum_{\sigma\in C_t}\sgn(\sigma)\,\sigma ,\qquad
 e_t=\kappa_t\{t\}
\]
the polytabloid of $t$, an integer combination of tabloids. Let
$\langle\ ,\ \rangle$ be the bilinear form for which tabloids are
orthonormal. We use three facts.
\begin{enumerate}
\item[(a)] For tableaux $t,u$ of shape $\lambda$,
 $\kappa_t\{u\}=\langle e_t,\{u\}\rangle\,e_t$ and
 $\langle e_t,\{u\}\rangle\in\{0,1,-1\}$.
\item[(b)] $\pi e_t=e_{\pi t}$ for $\pi\in\Sym_n$.
\item[(c)] If $t,u$ are standard and $\langle e_t,\{u\}\rangle\neq0$, then
 $\{u\}\trianglelefteq\{t\}$ in the dominance order of tabloids, and
 $\langle e_t,\{t\}\rangle=1$.
\end{enumerate}
For (a): if two entries of a column of $t$ lie in the same row of $u$, the
transposition $\tau$ exchanging them fixes $\{u\}$, and writing $\kappa_t$
as a sum of terms $\sgn(\sigma)\sigma(1-\tau)$ over coset representatives
gives $\kappa_t\{u\}=0$; no tabloid $\{\sigma t\}$ with $\sigma\in C_t$ has
this property, so $\langle e_t,\{u\}\rangle=0$ as well. Otherwise
$\{u\}=\{\sigma_0t\}$ for a unique $\sigma_0\in C_t$, and both sides equal
$\sgn(\sigma_0)e_t$. Fact (c) is the lemma behind the linear independence
of the standard polytabloids over every ring.

Let $t_1,\dots,t_d$ be the standard tableaux of shape $\lambda$, so that
$d=d_\lambda$, and let $Y_i$ be the word of $\{t_i\}$.

\begin{lemma}[independence]\label{lem:indep}
Over every field, the $d^2$ vectors
\[
 w_{ij}=\sum_{\pi:\ \pi Y_i=Y_j}e_\pi\ \in k^{\Sym_n}\qquad(1\le i,j\le d)
\]
are linearly independent. More precisely, there is a matrix with integer
entries that sends $w_{ij}$ to the basis vector $e_i\otimes e_j$.
\end{lemma}

\begin{proof}
View a vector of $\Z^{\Sym_n}$ as a function on $\Sym_n$, so that
$w_{ij}(\pi)=1$ if $\pi\{t_i\}=\{t_j\}$ and $0$ otherwise. For standard
tableaux $u,u'$ let $\pi_{uu'}$ be the permutation with $\pi_{uu'}u=u'$,
and define the integer functional
\[
 \Phi_{uu'}(f)=\sum_{\sigma\in C_u}\sgn(\sigma)\,f(\pi_{uu'}\sigma^{-1}).
\]
Since $\pi_{uu'}\sigma^{-1}\{t_i\}=\{t_j\}$ if and only if
$\sigma\,\pi_{uu'}^{-1}\{t_j\}=\{t_i\}$, facts (a) and (b) give
\begin{align*}
 \Phi_{uu'}(w_{ij})
 &=\bigl\langle\kappa_u\,\pi_{uu'}^{-1}\{t_j\},\{t_i\}\bigr\rangle
 =\bigl\langle e_u,\pi_{uu'}^{-1}\{t_j\}\bigr\rangle\,
  \bigl\langle e_u,\{t_i\}\bigr\rangle\\
 &=\bigl\langle e_{u'},\{t_j\}\bigr\rangle\,
  \bigl\langle e_u,\{t_i\}\bigr\rangle .
\end{align*}
Thus the matrix $\bigl(\Phi_{uu'}(w_{ij})\bigr)$, with rows indexed by
$(u,u')$ and columns by $(i,j)$, is the Kronecker square of
$c=(\langle e_u,\{t_i\}\rangle)_{u,i}$. By (c) the matrix $c$ is
unitriangular for any linear extension of the dominance order, so it is
invertible over $\Z$, and so is its Kronecker square. Composing $\Phi$ with
the inverse gives the required integer matrix.
\end{proof}

\subsection{Proof of the theorem on a one-point controller}

\emph{Upper bound.} In $\Delta_{A\cup s}(q^n)\otimes\Delta_{B\cup s}(q^n)$
the site $s$ holds a pair of words $(Y,Z)$, a site of $A$ holds $Y$ and a
site of $B$ holds $Z$. Apply at $s$ the linear map
$e_Y\otimes e_Z\mapsto\sum_{\pi:\,\pi Y=Z}e_\pi$ and the identity elsewhere.
The result is $T_n$. Hence
$F(T_n)\le q^{\,n(W(A\cup s)+W(B\cup s))}$.

\emph{Lower bound.} Choose $\lambda$ with $d_\lambda=d_n$ and words
$Y_1,\dots,Y_d$ as above. At one site of $A$ apply the projection onto the
span of the basis vectors whose word is some $Y_i$, and at one site of $B$
the projection onto those whose word is some $Y_j$; if the two sites
coincide, apply both conditions. The tensor becomes
\[
 \sum_{i,j}\ e_{Y_i}^{\otimes A}\otimes w_{ij}\otimes e_{Y_j}^{\otimes B},
\]
with the evident meaning at sites of $A\cap B$. By Lemma~\ref{lem:indep}
there is a linear map at $s$ sending $w_{ij}$ to $e_i\otimes e_j$. Relabel
$e_{Y_i}\mapsto e_i$ on $A$ and $e_{Y_j}\mapsto e_j$ on $B$. We obtain
\[
 \Delta_{A\cup s}(d)\otimes\Delta_{B\cup s}(d)\le T_n ,
 \qquad\text{whence}\qquad F(T_n)\ge d^{\,W(A\cup s)+W(B\cup s)} .
\]

\emph{Size of $d_n$.} The Robinson--Schensted--Knuth correspondence gives
$\sum_\lambda d_\lambda m_\lambda=q^n$, the sum over partitions of $n$ with
at most $q$ rows, where $m_\lambda$ is the number of semistandard tableaux
of shape $\lambda$ with entries in $[q]$. There are at most $(n+1)^{q-1}$
such partitions, and $m_\lambda\le(n+1)^{q(q-1)/2}$ by the Weyl dimension
formula. \qed

\begin{remark}
The proof gives the same bounds when $s$ also holds one or both words,
since $s$ can then apply the corresponding projections itself. Both
restrictions have integer coefficients. Every functional that is monotone
under restriction therefore takes on $T_n$ a value between its values on
the products of the two diagonals of dimensions $d_n$ and $q^n$.
\end{remark}

\subsection{The exact formula in characteristic zero}

\begin{proposition}\label{thm:exact}
Let $P=\{K,s,V\}$ with roles $Y$, $\pi$, $b$, and let the characteristic of
$k$ be zero or larger than $n$. Up to invertible maps at each site and a
zero part,
\[
 T_n\ \cong\ \bigoplus_{\lambda}\ \langle d_\lambda,d_\lambda,m_\lambda\rangle ,
 \qquad
 F(T_n)=\sum_\lambda d_\lambda^{\,d(s,K)+d(s,V)}\,m_\lambda^{\,d(K,V)}
\]
for every spectral point $F$, where $\lambda$ runs over the partitions of
$n$ with at most $q$ rows and $\langle d,d,m\rangle$ is the product of
wires of dimension $d$ from $s$ to $K$ and from $s$ to $V$ and of a wire of
dimension $m$ from $K$ to $V$.
\end{proposition}

\begin{proof}
$T_n$ is the structure tensor of the module $(k^q)^{\otimes n}$ over the
group algebra of $\Sym_n$. Under the hypothesis on the characteristic the
algebra is split semisimple, isomorphic to $\prod_\lambda M_{d_\lambda}(k)$
over all partitions of $n$ (Maschke's theorem; every field is a splitting
field for $\Sym_n$ \cite{James}), and its simple modules are the reductions
of the characteristic-zero ones. By Schur--Weyl duality in characteristic
zero, and since multiplicities of simple modules in a permutation module
are then the same as in characteristic zero, the module is the sum over
$\lambda$ with at most $q$ rows of $m_\lambda$ copies of the simple module
of dimension $d_\lambda$.
The structure tensor of $m$ copies of the standard module of $M_d(k)$ is
$\langle d,d,m\rangle$, and the factors with no copies contribute zero.
Spectral points are additive and multiplicative.
\end{proof}

The same argument applies to any finite group acting on a finite set over a
field where the group algebra is split semisimple. An abelian group has all
$d_\lambda=1$ and routes nothing through $s$.

\begin{remark}[entanglement]
Over $\C$, normalizing $T_n$ gives a state of three parties. It is obtained
from $n$ maximally entangled pairs of dimension $q$ between $K$ and $V$ by
a permutation of $V$'s half controlled by a uniform superposition at $s$.
The decomposition of Proposition~\ref{thm:exact} can be realized by unitary
maps: the Fourier transform of $\Sym_n$ at $s$ and the Schur--Weyl
transform at $K$ and $V$. Hence in the sector $\lambda$, of probability
$p_\lambda=d_\lambda m_\lambda/q^n$, the state is a product of three
maximally entangled pairs of dimensions $d_\lambda$, $d_\lambda$,
$m_\lambda$, and for fixed $q$
$I(K{:}V)=H(p)+2\,\E_p\log m_\lambda=O(\log n)$ and
$I(K{:}s)=I(V{:}s)=2n\log q-I(K{:}V)$: the controller becomes a hub.
\end{remark}

\begin{remark}[positive characteristic]
In characteristic $p\le n$ a second route gives the leading term, for fixed
$p$ and $q$. Let $D$ be a simple composition factor of dimension $m$ of the
module $(k^q)^{\otimes n}$. The structure tensor of a subquotient is a
restriction of the structure tensor of the module, and $D$ is absolutely
simple, so $T_n$ restricts to two wires of dimension $m$ through $s$. The
largest such $m$ is $q^{\,n-o(n)}$: by the theorem of Coulembier, Ostrik and
Tubbenhauer \cite{COT} the number $b_n$ of indecomposable summands of
$V^{\otimes n}$ satisfies $b_n^{1/n}\to\dim V$, here $b_n$ is the sum of the
dimensions of the simple modules involved, and there are polynomially many
of them. Theorem~\ref{thm:one} gives the sharper error
$O(\log n)$ without it.
\end{remark}

\section{Tree prices and an arbitrary controller}\label{sec:tree}

In this section $k=\C$ and the role assignment is arbitrary.

\subsection{Quantum functionals}
A \emph{cut} is a bipartition of $P$ into two nonempty parts. A family
$\mathcal B$ of cuts is non-crossing if for any two of its members some
part of one is contained in some part of the other. Let $\theta$ be a
probability distribution on $\mathcal B$ and let $F=F^\theta$ be the upper
quantum functional of \cite[Definition 3.14]{CVZ}. Write $\rk_b$ for the
rank of the flattening across $b$. We use:
\begin{enumerate}
\item[(Q1)] $F$ is a spectral point and
 $F\le\prod_{b\in\mathcal B}\rk_b^{\theta(b)}$; in fact $F$ is the largest
 spectral point below this product \cite[Theorem 6.8]{VZ}.
\item[(Q2)] For a nonzero tensor $t$ with normalization
 $\psi=t/\|t\|$, $\log F(t)\ge\sum_{b\in\mathcal B}\theta(b)\,H_b(t)$,
 where $H_b(t)$ is the entropy of the reduced state of $\psi$ on one part
 of $b$.
\end{enumerate}
For (Q2), recall that $\log F(t)$ is the supremum of
$\sum_b\theta(b)H(\lambda_b/N)$ over $N$ and partitions $\lambda_b$ of $N$
such that the product of the isotypic projections $P^b_{\lambda_b}$ does
not annihilate $t^{\otimes N}$; these projections commute
\cite[Section 6.7]{VZ}. For each $b$, the measure
$\lambda\mapsto\|P^b_\lambda\psi^{\otimes N}\|^2$ concentrates, as
$N\to\infty$, on diagrams with $\lambda/N$ close to the spectrum of the
reduced state \cite{KW,CM}. Since the projections commute and each family
sums to the identity, the joint measure is a probability measure with these
marginals, so some tuple with every $\lambda_b/N$ close to the corresponding
spectrum has nonzero weight. Continuity of the entropy gives (Q2).

A non-crossing family is the set of edges of a tree $\mathcal T$ with a map
from $P$ to its vertices, and conversely \cite{Bun}; the weights are edge
lengths. For
$X\subseteq P$ put $W(X)=\sum_b\theta(b)\,[\,b\text{ splits }X\,]$, the
length of the subtree spanned by $X$. By (Q1) and (Q2) applied to
$\Delta_X(D)$, whose reduced states are flat, $F(\Delta_X(D))=D^{W(X)}$, so
this is the width of $X$. That the explicit families of spectral points
give exactly tree metrics on wires is \cite[Theorem A]{Ald}.

\subsection{One cut}
Let $b=(L\mid R)$ be a cut. A part \emph{holds} a label if one of its sites
does. Let $N_\tau$ be the number of words of type $\tau$, where the type of
a word is its vector of letter counts, and let
$p_\lambda=d_\lambda m_\lambda/q^n$.

\begin{lemma}\label{lem:cut}
The flattening rank and the entropy of $T_n$ across $b$ are as follows.
\begin{enumerate}
\item[(i)] If both parts hold $\pi$: the rank is $n!\,q^n$ if both parts
 hold a word and $n!$ otherwise, and the entropy is the logarithm of the
 rank.
\item[(ii)] If $R$ holds $\pi$ and $L$ does not, and $L$ holds no word: the
 rank is $1$.
\item[(iii)] If $R$ holds $\pi$ and $L$ holds exactly one of the two words:
 the rank is $q^n$ and the entropy is $n\log q$.
\item[(iv)] If $R$ holds $\pi$ and a word, and $L$ holds both words and no
 $\pi$: the rank is $\sum_\tau N_\tau^2$ and the entropy is
 $n\log q+\sum_\tau q^{-n}N_\tau\log N_\tau$.
\item[(v)] If $R$ holds only $\pi$ and $L$ holds both words: the rank is
 $\sum_\lambda d_\lambda^2$ and the entropy is
 $H(p)+2\sum_\lambda p_\lambda\log d_\lambda$.
\end{enumerate}
In cases \emph{(iv)} and \emph{(v)} the rank is at most $q^{2n}$ and the
entropy is at least $2n\log q-(q^2-1)\log(n+1)$.
\end{lemma}

\begin{proof}
The flattening is $\sum_{\pi,Y}e_{\ell_L(\pi,Y)}\otimes e_{\ell_R(\pi,Y)}$,
where $\ell_L,\ell_R$ collect the labels held by the two parts. A part that
holds $\pi$ and a word determines $(\pi,Y)$.

(i) If both parts hold a word, $\ell_L$ and $\ell_R$ are injective. If only
$L$ does, $\ell_R=\pi$ and the vectors $\sum_Ye_{\ell_L(\pi,Y)}$ have
disjoint supports and equal norms. (ii) is clear. (iii) Say $L$ holds $Y$
only. The other word is held in $R$, so $R$ determines $(\pi,Y)$, and the
flattening is $\sum_Ye_Y\otimes\sum_\pi e_{\ell_R(\pi,Y)}$ with disjoint
supports and equal norms. (iv) Now the flattening is
$\sum_{(Y,Z)}e_{(Y,Z)}\otimes\sum_{\pi:\pi Y=Z}e_{\ell_R(\pi,Y)}$ over
pairs of words of equal type, with disjoint supports and squared norms
$n!/N_{\tau(Y)}$. (v) The flattening is
$\sum_\pi\bigl(\sum_Ye_{(Y,\pi Y)}\bigr)\otimes e_\pi$. Its rank is the
dimension of the span of the permutation matrices of $\Sym_n$ acting on
$(\C^q)^{\otimes n}$, and its reduced state on $L$ is the state on $K,V$ of
Theorem~\ref{thm:exact}, with eigenvalues $p_\lambda/d_\lambda^2$ of
multiplicity $d_\lambda^2$.

For the bounds, $\sum_\tau q^{-n}N_\tau\log N_\tau=n\log q-H(\tau)$, where
$H(\tau)\le(q-1)\log(n+1)$ is the entropy of the type of a uniform word,
and $H(p)+2\sum p_\lambda\log d_\lambda
=2n\log q-H(p)-2\sum p_\lambda\log m_\lambda$, with
$H(p)\le(q-1)\log(n+1)$ and $\log m_\lambda\le\frac{q(q-1)}2\log(n+1)$.
\end{proof}

\subsection{Proof of the theorem on tree prices}
For a cut $b=(L\mid R)$ let $c_b=1$ if both parts hold $\pi$ and $c_b=0$
otherwise. If $c_b=1$ let $u_b=1$ if both parts hold a word and $u_b=0$
otherwise. If $c_b=0$ and $R$ holds $\pi$, let $u_b$ be the number of words
held by $L$. By Lemma~\ref{lem:cut}, for every cut
\begin{align*}
 H_b(T_n)&\ge c_b\log n!+u_b\,n\log q-(q^2-1)\log(n+1),\\
 H_b(T_n)&\le\log\rk_b(T_n)\le c_b\log n!+u_b\,n\log q .
\end{align*}
By (Q1) and (Q2), $\log F(T_n)$ lies between the $\theta$-averages of the
two right-hand sides. It remains to identify the averages.

The cuts with $c_b=1$ are those that split $C$, so
$\sum_b\theta(b)c_b=W(C)$; in the tree they are the edges of the hull of
$C$. Let $\mathcal T_{\bowtie}$ be the tree obtained from two copies
$\mathcal T^{(1)},\mathcal T^{(2)}$ of $\mathcal T$ by identifying the two
copies of the hull of $C$ (of the vertex of $C$, if all sites of $C$ lie at
one vertex). Mark the copies in $\mathcal T^{(1)}$ of the sites of $A$ and
the copies in $\mathcal T^{(2)}$ of the sites of $B$, and let $\tw$ be the
length of the subtree of $\mathcal T_{\bowtie}$ spanned by the marked
vertices.

\begin{lemma}\label{lem:span}
$\sum_b\theta(b)\,u_b=\tw$. If $A=\{K\}$ and $B=\{V\}$, then
\[
 \tw=\min_{h\in\hull(C)}\bigl(d(K,h)+d(h,V)\bigr).
\]
\end{lemma}

\begin{proof}
An edge of a tree lies in the subtree spanned by a set of vertices exactly
when both components of its complement contain a vertex of the set. An
edge $b$ of the hull occurs once in $\mathcal T_{\bowtie}$, and both
components contain a marked vertex exactly when both parts of $b$ hold a
word. An edge $b=(L\mid R)$ outside the hull, with $C$ in $R$, occurs
twice. Removing its copy in $\mathcal T^{(1)}$ separates the copy of $L$ in
$\mathcal T^{(1)}$ from the rest, which contains all marked copies of $B$.
So this copy is spanned exactly when $L$ holds $Y$, and likewise the copy
in $\mathcal T^{(2)}$ is spanned exactly when $L$ holds $b$. The total is
$u_b$. With one data site and one output site the spanned subtree is the
path between them in $\mathcal T_{\bowtie}$, which passes through the hull.
\end{proof}

This proves Theorem~\ref{thm:tree}. \qed

\begin{remark}
For a one-point controller Theorem~\ref{thm:tree} agrees with
Theorem~\ref{thm:one}: the two copies of the tree are glued at one vertex.
With at least two controller sites the value does not depend on where the
words sit relative to individual controller sites, only relative to the
hull.
\end{remark}

\section{The Euclidean plane}\label{sec:euclid}

\subsection{The setting of the manuscript}
We recall what we use from the section ``Reflection by a controlled
permutation'' of \cite{OAR}, December 11 edition. For a finite nonempty set
$X$ of points of the plane let $W(X)$ be half the perimeter of the convex
hull of $X$, a segment having perimeter twice its length. A \emph{geometric
tensor functional} over $\F_q$, in the sense of \cite{OAR}, is a real
function $J$ on nonzero tensors over $\F_q$ whose indices are placed at
points of the plane, with the following properties: it is additive on
tensor products; local linear maps cannot increase it; it is homogeneous of
degree one under dilations of the placement; moving an index of dimension
$r$ by a distance $\varepsilon$ changes it by at most $\varepsilon\log r$;
it is jointly convex in the positions of the indices; and a direct sum on a
set $X$ combines the values $c_j$ of its summands into
$W(X)\log\sum_j\exp(c_j/W(X))$, or into their maximum if $W(X)=0$. For
such a $J$, on each finite set of at
least two points it is a positive multiple of the logarithm of a spectral
point, a label of dimension $D$ copied on $X$ has price $W(X)\log D$, and a
label copied on $X$ can be copied to any point of the hull of $X$ at no
cost. The price $J$ of \cite{OAR} is a geometric tensor functional over
$\F_q$, obtained from an existence statement; it is not given by a formula.

Two remarks on how we use \cite{OAR}. First, as far as we can see, the
section on reflection and the lemma ``Reveal'' of \cite{OAR} use only the
properties just listed, so that their statements hold for every geometric
tensor functional over $\F_q$; this is the form in which we take them as
given. Second, these properties are preserved when the placement is
composed with an isometry of the plane, because $W$ is; for a translation
this uses that a geometric tensor functional is invariant under common
translations of the placement, as shown in \cite{OAR}. Hence a statement
that \cite{OAR} proves for the horizontal axis and the origin holds, for
the same $J$, for every line and every point of it. We do not assume that
$J$ itself takes equal values on congruent placements; prices with this
additional property exist by \cite[Theorem~1.1]{OAE}.

Let $S$ be a finite set of points of positive diameter, the controller, and
let $H$ be its convex hull. Take two copies of the plane, the \emph{pages},
identified along $S$. For a tensor $U$ on the pages, its \emph{twist}
$\mathcal T_n(U)$ is obtained from $U^{\otimes n}$ by permuting the $n$
copies by $\pi$ at the points of the second page outside $S$ and summing
over $\pi$
with $\pi$ copied on $S$; put $t_n(U)=J(\mathcal T_n(U))-W(S)\log n!$ and
$t(U)=\lim t_n(U)/n$. For a wire $E$ of dimension $D$ from a point $K$ of
the first page to a point $V$ of the second, $\mathcal T_n(E)$ is the
tensor $T_n$ of Definition~\ref{def:tensor} for the alphabet $[D]$, with
$Y$ at $K$, $\pi$ on $S$ and $\pi Y$ at $V$. The manuscript proves:
\begin{enumerate}
\item[(O1)] \emph{(Twist.)} The limit $t(U)$ exists and equals
 $\sup_nt_n(U)/n$. It is monotone under
 restriction and additive on products with a tensor supported on one
 page, where it agrees with $J$. If the full set of permutations is
 replaced by a list of length $l$, with the list index copied on $S$ and
 $W(S)\log l$ subtracted, the resulting value is at most $t_n(U)$; this
 last statement is established inside the proof of the lemma on the twist
 in \cite{OAR}.
\item[(O2)] \emph{(Controlled vectors.)} Suppose $S$ lies in the closed
 lower half-plane and contains the origin $O$, and let $a=(0,1)$. For
 $m\ge1$, $d\ge2$ and vectors $v_1,\dots,v_m\in\F_q^d$ placed at $a$ put
 $X=\sum_{c=1}^m e_c^{\otimes S}\otimes v_c$. Then the supremum of
 $(J(X)-W(S)\log m)/\log d$ over all such nonzero $X$ equals $1$.
\item[(O3)] \emph{(Wire witness.)} In the situation of \emph{(O2)}, for the
 wire $E$ between the two copies of $a$, $t(E)=2\log D$.
\item[(O4)] \emph{(Reflected diagonals.)} If moreover $O$ is interior to
 the interval $I$ spanned by the points of $S$ on the horizontal axis, and
 $A$, $B$ are finite nonempty subsets of $I\times[0,\infty)$, then a label of
 dimension $D$ on $A$ on the first page and on $B$ on the second has
 $t=W(A\cup B')\log D$, where $B'$ is the mirror image of $B$.
\item[(O5)] \emph{(Reveal.)} If a tensor carries a label of dimension $d$
 copied on a finite nonempty set $X$ of points, copying the label also on
 the points of a finite set $X'\supseteq X$ increases $J$ by at most
 $(W(X')-W(X))\log d$, whatever the other indices of the tensor are.
\end{enumerate}
Statements \emph{(O1)}--\emph{(O4)} are in the section on reflection of
\cite{OAR}; \emph{(O5)} is its Lemma ``Reveal''. By the second remark
above, \emph{(O2)}--\emph{(O4)} hold with every line in the place of the
horizontal axis and every point of it as origin. When several controllers
occur we write $t^S$ and $t^S_n$ for the quantities defined with the
controller $S$.

\begin{remark}[rotation]\label{rem:rot}
Statements \emph{(O2)} and \emph{(O3)} apply to every point $p\notin H$.
Let $h$ be the nearest point of $H$ and add it to $S$, which changes
neither $W(S)$ nor $t$, since copies of $\pi$ extend to $H$ at no cost.
Choose coordinates with origin $h$, vertical axis along $p-h$ and unit of
length $|p-h|$; this is the composition of an isometry and a dilation, and
$J$ is homogeneous under dilations. Then $S$ lies in the closed lower
half-plane. Hence the supremum in \emph{(O2)} for vectors placed at $p$ is
$\dist(p,H)$, and the wire between the two copies of $p$ has
$t=2\dist(p,H)\log D$.
\end{remark}

\subsection{The same distances in two spaces}
Let the controller be $\{(-T,0),(T,0)\}$ and let both ends of the wire be
at $a=(0,1)$. The three distances $2T$, $\sqrt{T^2+1}$, $\sqrt{T^2+1}$ are
also those of a tripod with legs $T$, $T$ and $\sqrt{T^2+1}-T$, which is
the tree of the quantum functional with these wire distances. In the plane
the hull of the controller is a segment at distance $1$ from $a$. In the
tripod it is the path through the centre, at distance $\sqrt{T^2+1}-T$.

\begin{table}[ht]
\begin{tabular}{c|cc|cc}
 & \multicolumn{2}{c|}{tripod (Theorem \ref{thm:tree})}
 & \multicolumn{2}{c}{plane (\cite{OAR})}\\
$T$ & distance to hull & value & distance to hull & value\\ \hline
$0.5$ & $0.618$ & $1.236$ & $1$ & $2$\\
$1$ & $0.414$ & $0.828$ & $1$ & $2$\\
$3$ & $0.162$ & $0.325$ & $1$ & $2$\\
$10$ & $0.050$ & $0.100$ & $1$ & $2$
\end{tabular}
\medskip
\caption{Value per lane, in units of $\log q$, after subtracting the price
$W(C)\log n!$ of the controller. In both columns it is twice the distance
from the ends to the hull.}\label{tab:tripod}
\end{table}

So two prices that agree on every wire and every shared label among these
three sites give $T_n$ different values. Restrictions cannot detect the
difference: a lower bound obtained by exhibiting diagonals inside a tensor
is at most the integral over the lines of the plane of the logarithm of the
flattening rank across the line, because flattening ranks are monotone and
multiplicative and the lines separating a set $X$ have measure $W(X)$. For
the three sites above this integral is $W(C)\log n!$ plus the tripod value.

\subsection{A direct construction for a common nearest point}
The following statement is contained in Theorem~\ref{thm:plane}. We give
its direct proof because it uses only \emph{(O1)} and \emph{(O2)}, and not
the unfolding of the two pages on which \emph{(O4)} rests, and because it
exhibits the independent families of vectors inside the twisted wire.

\begin{proposition}[two-ended wire witness; conditional on \cite{OAR}]\label{prop:two}
Let $H$ be the convex hull of the controller $S$ and let $K$, $V$ be points
of the plane outside $H$. Let $E$ be a wire of dimension $D$ from $K$ on
the first page to $V$ on the second page. Then
\[
 t(E)\ \ge\ \bigl(\dist(K,H)+\dist(V,H)\bigr)\log D .
\]
If $K$ and $V$ have the same nearest point $h$ of $H$, then
$t(E)=\bigl(|K-h|+|h-V|\bigr)\log D$.
\end{proposition}

\begin{proof}
We follow the proof of \emph{(O3)} in \cite{OAR}, with two families of
vectors instead of one. For $D=1$ there is nothing to prove, so let
$D\ge2$. Write $r_K=\dist(K,H)$ and $r_V=\dist(V,H)$. We use the \emph{sum
bound} of \cite{OAR}: an ordinary sum of $N$ tensors on a finite set $R$ of
points has price at most the largest price of a summand plus $W(R)\log N$.

\emph{Families.} Add to $S$ the nearest points of $H$ to $K$ and to $V$;
this changes neither $W(S)$ nor $t$. By Remark~\ref{rem:rot}, for every
$\varepsilon>0$ there are families
\[
 X=\sum_{c=1}^{m_1}e_c^{\otimes S}\otimes v_c,\qquad
 X'=\sum_{c'=1}^{m_2}e_{c'}^{\otimes S}\otimes w_{c'},
\]
with $v_c\in\F_q^{d_1}$ placed at $K$ and $w_{c'}\in\F_q^{d_2}$ placed at
$V$, $d_1,d_2\ge2$, such that
\begin{align*}
 J(X)&\ge W(S)\log m_1+(1-\varepsilon)\,r_K\log d_1,\\
 J(X')&\ge W(S)\log m_2+(1-\varepsilon)\,r_V\log d_2 .
\end{align*}

\emph{Common dimension.} For an integer $a\ge1$ let
$b=\lfloor a\log d_1/\log d_2\rfloor$, so that
$d_2^{\,b}\le d_1^{\,a}<d_2^{\,b+1}$, and put $d=d_1^{\,a}$. Replace $X$ by
$X^{\otimes a}$ and $X'$ by $X'^{\otimes b}$, padding the vectors of the
latter with zeros to dimension $d$. Prices and the terms $W(S)\log m_i$ are
additive under tensor powers, and padding changes a tensor only up to
restriction in both directions. Renaming the numbers of labels $m_1$,
$m_2$, we obtain families with vectors in $\F_q^{d}$ and
\[
 J(X)\ge W(S)\log m_1+g_K,\qquad J(X')\ge W(S)\log m_2+g_V,
\]
where $g_K=(1-\varepsilon)\,r_K\log d$ and
$g_V=(1-\varepsilon)\,r_V(\log d-\log d_2)$, with $d_2$ the original
dimension.

\emph{Good types.} Fix $l\ge1$. Decomposing $X^{\otimes l}$ by the type of
the label sequence, that is by the vector of counts $(n_c)$, writes it as a
sum of at most $(l+1)^{m_1}$ tensors. By the sum bound some type $\tau_1$
has $J(X_{\tau_1})\ge l\,J(X)-O(\log l)$, where $X_{\tau_1}$ is the part of
$X^{\otimes l}$ of that type. Choose $\tau_2=(n'_{c'})$ for $X'$ in the same
way.

\emph{Common labels and common type.} Let $\Lambda=[m_1]\times[m_2]$. The
label $(c,c')$ carries $v_c$ at $K$ and $w_{c'}$ at $V$. Let $\tau$ be the
type of the sequences in $\Lambda^{l^2}$ with $n_cn'_{c'}$ occurrences of
$(c,c')$, and let $N_\tau$ be the number of such sequences. For a sequence
$\lambda=((c_j,c'_j))_j$ put
\[
 Z_\tau=\sum_{\lambda\text{ of type }\tau}e_\lambda^{\otimes S}\otimes
 \bigotimes_{j=1}^{l^2}v_{c_j},\qquad
 Z'_\tau=\sum_{\lambda\text{ of type }\tau}e_\lambda^{\otimes S}\otimes
 \bigotimes_{j=1}^{l^2}w_{c'_j},
\]
placed at $K$ and at $V$ respectively. We claim that
\begin{align*}
 J(Z_\tau)-W(S)\log N_\tau&\ge l^2g_K-O(l\log l),\\
 J(Z'_\tau)-W(S)\log N_\tau&\ge l^2g_V-O(l\log l).
\end{align*}
The first components of the sequences of type $\tau$ are the sequences in
$[m_1]^{l^2}$ with $l\,n_c$ occurrences of $c$. Let $N_1\le m_1^{\,l^2}$ be
their number. Each of them is the first component of the same number
$N_\tau/N_1$ of sequences of type $\tau$, and the vector at $K$ depends only
on the first component. Relabelling at the points of $S$ therefore gives
$Z_\tau\cong X_{l\tau_1}\otimes\Delta_S(N_\tau/N_1)$, where $X_{l\tau_1}$ is
the part of $X^{\otimes l^2}$ whose label sequence has $l\,n_c$ occurrences
of $c$. Projecting one point of $S$ onto the concatenations of $l$ sequences
of type $\tau_1$ shows that $X_{l\tau_1}\ge X_{\tau_1}^{\otimes l}$. Hence
\begin{align*}
 J(Z_\tau)-W(S)\log N_\tau&=J(X_{l\tau_1})-W(S)\log N_1\\
 &\ge l\,J(X_{\tau_1})-l^2\,W(S)\log m_1
 \ \ge\ l^2g_K-O(l\log l).
\end{align*}
The same argument applies to $Z'_\tau$.

\emph{Matching.} Let $\beta=\lceil\log_D(2d)\rceil$ and $L=D^\beta\ge2d$,
and let $\mathcal A$ be the set of $d\times L$ matrices of full row rank
over $\F_q$. For every label $(c,c')$ there is a bijection $\sigma_{c,c'}$
of $\mathcal A$ with
$A\,\sigma_{c,c'}(A)^{\mathsf T}=v_c\,w_{c'}^{\mathsf T}$. Indeed the
bipartite graph of the pairs $(A,B)$ with
$AB^{\mathsf T}=v_cw_{c'}^{\mathsf T}$ contains the edge
$([I,0,0],[w_{c'}v_c^{\mathsf T},I,0])$ and is invariant under
$(A,B)\mapsto(Ag,Bg^{-\mathsf T})$ for invertible $g$, which acts
transitively on each side. So it is regular of positive degree on two parts
of equal size, and Hall's theorem applies.

\emph{The list.} Take $n=\beta\,l^2\,|\mathcal A|$ lanes, grouped into
blocks of $\beta$ consecutive lanes, so that the wire restricted to a block
is a wire of dimension $L$. At each end assign $l^2$ blocks to every matrix
of $\mathcal A$. A list index consists of a sequence of type $\tau$ for
every matrix at each end, that is of $2|\mathcal A|$ sequences; the list
has length $N_\tau^{\,2|\mathcal A|}$. For a list index, pair the blocks
with matrix $A$ and label $(c,c')$ at the first end with the blocks with
matrix $\sigma_{c,c'}(A)$ and the same label at the second end. The numbers
agree because both sequences have type $\tau$ and $\sigma_{c,c'}$ is a
bijection. This defines a permutation of the blocks, hence of the lanes,
keeping the order of the lanes inside a block. Twist the wire by this list
and apply to every block the matrix assigned to it. A paired wire of
dimension $L$ becomes
$A\,\sigma_{c,c'}(A)^{\mathsf T}=v_c\otimes w_{c'}$: the block at the first
end receives $v_c$ and the block at the second end receives $w_{c'}$. The
result is the product of $|\mathcal A|$ copies of $Z_\tau$ at $K$ and
$|\mathcal A|$ copies of $Z'_\tau$ at $V$, with independent labels all
copied on $S$.

\emph{Conclusion.} By \emph{(O1)} applied to this list, and since $J$ is
additive on tensor products,
\begin{align*}
 t_n(E)&\ge|\mathcal A|\bigl(J(Z_\tau)+J(Z'_\tau)\bigr)
 -2|\mathcal A|\,W(S)\log N_\tau\\
 &\ge|\mathcal A|\bigl(l^2(g_K+g_V)-O(l\log l)\bigr).
\end{align*}
Since $t(E)=\sup_nt_n(E)/n$, dividing by $n=\beta\,l^2|\mathcal A|$ and
letting $l\to\infty$ gives $t(E)\ge(g_K+g_V)/\beta$. Now let $a\to\infty$.
Then $d\to\infty$, $(\log d)/\beta\to\log D$ and $(\log d_2)/\beta\to0$, so
$t(E)\ge(1-\varepsilon)(r_K+r_V)\log D$. Finally let $\varepsilon\to0$.

For the upper bound, copy $\pi$ to a point $h$ of $H$ at no cost. The
twisted wire is then a restriction of the product of a label of dimension
$n!$ on $S\cup\{h\}$ and two wires of dimension $D^n$, from $K$ to $h$ and
from $h$ to $V$. Hence $t(E)\le(|K-h|+|h-V|)\log D$ for every $h\in H$. If
$h$ is the nearest point of $H$ to both $K$ and $V$, the two bounds agree.
\end{proof}

\subsection{The principle in the plane}\label{sec:plane}

For points $K$, $V$ of the plane put
\[
 \delta(K,V)=\min_{h\in H}\bigl(|K-h|+|h-V|\bigr).
\]
It is the distance between $K$ on one plane and $V$ on another when the two
planes are glued along $H$. The proof of Theorem~\ref{thm:plane} rests on
the following comparison.

\begin{lemma}[a larger controller]\label{lem:mono}
Let $S\subseteq S'$ be finite sets of points of positive diameter, and let
$U$ be a tensor on the two pages with no index at a point of
$S'\setminus S$. Then $t^{S'}_n(U)\le t^S_n(U)$ for every $n$, and hence
$t^{S'}(U)\le t^S(U)$.
\end{lemma}

\begin{proof}
Since $U$ has no index at the points of $S'\setminus S$, the twist of $U$
for the controller $S'$ is the twist for $S$ with the label $\pi$, of
dimension $n!$, copied also at the points of $S'\setminus S$. By
\emph{(O5)} this increases $J$ by at most $(W(S')-W(S))\log n!$, which is
the amount by which the subtracted term increases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plane}]
The inequality $t(E)\le\delta(K,V)\log D$ was shown at the end of the proof
of Proposition~\ref{prop:two}, for arbitrary $K$ and $V$. For the lower
bound let $h\in H$ attain the minimum.

\emph{First case: $h$ lies on the segment from $K$ to $V$.} This includes
the cases $K\in H$ and $V\in H$. Then $\delta(K,V)=|K-V|$. The list
consisting of the identity permutation alone turns the twist into $n$
copies of the wire from $K$ to $V$ in the plane, of price $n|K-V|\log D$,
so $t_n(E)\ge n|K-V|\log D$ by \emph{(O1)}.

\emph{Second case: $h$ does not lie on that segment.} Then $h\ne K$,
$h\ne V$, and the unit vectors
\[
 \xi=\frac{K-h}{|K-h|},\qquad\eta=\frac{V-h}{|V-h|}
\]
satisfy $\nu=\xi+\eta\ne0$. The function $g\mapsto|K-g|+|g-V|$ is convex
and differentiable at $h$, with gradient $-\nu$. Since $h$ minimizes it on
the convex set $H$,
\[
 \langle\nu,g-h\rangle\le0\qquad(g\in H).
\]
Let $\ell$ be the line through $h$ orthogonal to $\nu$. Then $H$ lies in the
closed half-plane $\{x:\langle\nu,x-h\rangle\le0\}$, while
$\langle\nu,K-h\rangle=|K-h|\,(1+\langle\xi,\eta\rangle)>0$ and likewise
$\langle\nu,V-h\rangle>0$, so that $K$ and $V$ lie in the opposite open
half-plane. Since $\xi$ and $\eta$ are unit vectors, $\xi-\eta$ is
orthogonal to $\nu$. The reflection in $\ell$ fixes $h$, changes the sign of
the component along $\nu$ and keeps the component along $\xi-\eta$, so it
sends the direction $\eta=\frac12(\nu-(\xi-\eta))$ to
$\frac12(-\nu-(\xi-\eta))=-\xi$. Hence the mirror image of $V$ in $\ell$ is
$V'=h-|V-h|\,\xi$, the point $h$ lies on the segment from $K$ to $V'$, and
\[
 |K-V'|=|K-h|+|h-V|=\delta(K,V).
\]
This is the reflection property of the ellipse with foci $K$ and $V$
through $h$, to which $\ell$ is tangent.

Choose points $a$, $b$ of $\ell$ on the two sides of $h$, so far from $h$
that the orthogonal projections of $K$ and $V$ on $\ell$ lie between them,
and put $S'=S\cup\{h,a,b\}$. Take $\ell$ as horizontal axis and $h$ as
origin, with $K$ and $V$ in the upper half-plane. Then $S'$ lies in the
closed lower half-plane and contains the origin, the points of $S'$ on the
axis span an interval $I\supseteq[a,b]$ with the origin in its interior,
and $K$, $V$ lie in $I\times[0,\infty)$. By \emph{(O4)} for the controller
$S'$, with $A=\{K\}$ and $B=\{V\}$,
\[
 t^{S'}(E)=W(\{K,V'\})\log D=|K-V'|\log D=\delta(K,V)\log D .
\]
The wire $E$ has no index at $h$, $a$ or $b$, so Lemma~\ref{lem:mono} gives
$t^S(E)\ge t^{S'}(E)$.
\end{proof}

\begin{example}\label{ex:open}
Let $S=\{(0,0),(1,0)\}$, so that $H=[0,1]\times\{0\}$, and let $K=(-1,1)$,
$V=(1,4)$. The shortest path through $H$ passes through $h=(0,0)$ and has
length $\sqrt2+\sqrt{17}\approx5.537$, so
$t(E)=(\sqrt2+\sqrt{17})\log D$. Neither the nearest points of $H$ nor the
line of the controller give this value: the nearest points are $(0,0)$ for
$K$ and $(1,0)$ for $V$, with $\dist(K,H)+\dist(V,H)=4+\sqrt2\approx5.414$,
and the mirror image $(1,-4)$ of $V$ in the horizontal axis is at distance
$\sqrt{29}\approx5.385$ from $K$, the segment between them meeting the axis
at $x=-3/5$, outside $H$. In the proof, $\xi=(-1,1)/\sqrt2$,
$\eta=(1,4)/\sqrt{17}$ and $\nu\approx(-0.465,1.677)$. The second point of
the controller lies strictly below $\ell$, because
$\langle\nu,(1,0)\rangle<0$, and the mirror image of $V$ in $\ell$ is
$V'=\sqrt{17/2}\,(1,-1)\approx(2.915,-2.915)$.
\end{example}

\begin{corollary}[hidden matrices; conditional on \cite{OAR}]\label{cor:matrices}
For $m\ge1$, $d\ge2$ and $d\times d$ matrices $M_1,\dots,M_m$ over $\F_q$,
regarded as tensors with the row index at $K$ and the column index at $V$,
put $X=\sum_{c=1}^me_c^{\otimes S}\otimes M_c$. If $X\ne0$, then
\[
 J(X)-W(S)\log m\ \le\ \delta(K,V)\log d ,
\]
and the supremum of $(J(X)-W(S)\log m)/\log d$ over all such $X$ is
$\delta(K,V)$. It is approached by the twisted wires $\mathcal T_n(E)$.
\end{corollary}

\begin{proof}
Let $h\in H$. The tensor $X$ is a restriction of the product of a label of
dimension $m$ on $S\cup\{h\}$ and two wires of dimension $d$, from $h$ to
$K$ and from $h$ to $V$: apply at $h$ the linear map
$e_c\otimes e_i\otimes e_j\mapsto(M_c)_{ij}\,e_c$ and then, if
$h\notin S$, the map $e_c\mapsto1$. Since $W(S\cup\{h\})=W(S)$,
this gives $J(X)\le W(S)\log m+(|K-h|+|h-V|)\log d$. Conversely, the twist
$\mathcal T_n(E)$ of a wire of dimension $D\ge2$ is of this form, with
$m=n!$, $d=D^n$ and the permutation matrices of the lanes as $M_c$, and for
it $(J-W(S)\log m)/\log d=t_n(E)/(n\log D)$, which tends to $\delta(K,V)$
by Theorem~\ref{thm:plane}.
\end{proof}

Statement \emph{(O2)}, in the form of Remark~\ref{rem:rot}, says that a
label on $S$ selects vectors at a point
$p$ with a normalized price of at most $\dist(p,H)$ per unit of $\log d$,
and that this is sharp. Corollary~\ref{cor:matrices} is the corresponding
statement for matrices between two points, with the shortest path through
$H$ in the place of the distance to $H$. In particular no family of
operations selected by a label on $S$ is asymptotically more expensive, per
unit of $\log d$, than a hidden permutation of lanes.

The comparison with a larger controller also extends \emph{(O4)}.

\begin{proposition}[reflected labels without the strip; conditional on \cite{OAR}]\label{prop:diag}
Let $\ell$ be a line such that $H$ lies in one of its closed half-planes,
let $A$, $B$ be finite nonempty subsets of the other closed half-plane, and
let $B'$ be the mirror image of $B$ in $\ell$. Let $U$ be a label of
dimension $D$ on $A$ on the first page and on $B$ on the second. Then
\[
 t(U)\ \ge\ W(A\cup B')\log D .
\]
If the convex hull of $A\cup B'$ meets $\ell$ in a subset of $H$, then
equality holds.
\end{proposition}

\begin{proof}
Choose three distinct points $a$, $o$, $b$ of $\ell$ outside $A\cup B$,
with $o$ between $a$ and $b$, such that the orthogonal projections of $A$
and $B$ on $\ell$ lie between $a$ and $b$, and put $S'=S\cup\{a,o,b\}$. With $\ell$ as horizontal axis and $o$ as
origin, \emph{(O4)} applies to the controller $S'$ and gives
$t^{S'}(U)=W(A\cup B')\log D$. Lemma~\ref{lem:mono} gives
$t^S(U)\ge t^{S'}(U)$.

Now let $Q$ be the convex hull of $A\cup B'$. Since $A$ and $B'$ lie in
opposite closed half-planes of $\ell$, the set $Q\cap\ell$ is a point or a
segment; let $E_0$ consist of its endpoints and suppose $E_0\subset H$. The
proof of the upper bound of \emph{(O4)} in \cite{OAR} uses the strip only
to ensure that the points of $E_0$ belong to $H$, so that the permutation
can be copied there at no cost. It applies without change: generate the
label in $n$ lanes on $A\cup E_0$, copy $\pi$ to $E_0$, compute the permuted
label there and reveal it on $B$, which by \emph{(O5)} increases $J$ by at
most $(W(B\cup E_0)-W(E_0))\,n\log D$, and forget the auxiliary copies at
$E_0$. Since $W(B\cup E_0)=W(B'\cup E_0)$,
\[
 t(U)\le\bigl(W(A\cup E_0)+W(B'\cup E_0)-W(E_0)\bigr)\log D
 =W(A\cup B')\log D ,
\]
because $\ell$ cuts $Q$ into the convex hulls of $A\cup E_0$ and of
$B'\cup E_0$, whose half perimeters add up to the half perimeter of $Q$
plus the length $W(E_0)$ of the common edge.
\end{proof}

For $A=\{K\}$, $B=\{V\}$ and the line $\ell$ of the proof of
Theorem~\ref{thm:plane}, the hull of $A\cup B'$ is the segment from $K$ to
$V'$, which meets $\ell$ at $h\in H$; this is the second case of that
proof. Statement \emph{(O4)} is the case in which $\ell$ contains a side of
the controller and $A$, $B$ lie above that side.

\begin{remark}[the mirror bound of \cite{OAR}]\label{rem:mirror}
The theorem ``Mirror bound'' of \cite{OAR} concerns a word held on a set
$K_1$, a permutation held on a controller $S$ and the permuted word
revealed at the point $(-1,1)$. It bounds from below the limit of
$C_n/(n\log q)$, where $C_n$ is the price of this tensor minus
$W(K_1)\,n\log q+W(S)\log n!$. Its first two hypotheses concern the
holding sets $K_0\subseteq K_1$ of the word. The third asks that $S$
contain the origin, lie in the closed lower half-plane, and that its points
on the horizontal axis span an interval containing $[-T,T]$ and the
horizontal projection of $K_0$. By \emph{(O5)}, copying the permutation to
further points increases the price by at most the increase of
$W(S)\log n!$, so $C_n$ does not increase when the controller is enlarged.
Adding to $S$ the origin and two points of the axis, far enough on the two
sides, therefore shows that the lower bound of that theorem holds, with the
lower limit of $C_n/(n\log q)$ in the place of its limit, for every finite
nonempty set $S$ contained in the closed lower half-plane. The horizontal
extent of the controller is not needed.
\end{remark}

\begin{remark}
The values at coincident ends do not determine the values at distinct ends
by metric geometry alone. Glue two planes along the segment
$H=[-T,T]\times\{0\}$ and insert a flat sector of angle $\pi-\vartheta$
between a ray from the endpoint $e=(T,0)$ in the first plane and a ray from
$e$ in the second. Let the two rays make angles $\alpha$, $\beta$ with the
positive horizontal axis, and suppose
\[
 \vartheta=|\alpha-\beta|>0,\qquad\vartheta+|\alpha|+|\beta|\le\pi .
\]
The link of $e$ has no closed geodesic shorter than $2\pi$, so the space
has nonpositive curvature. In it the two copies of every point $p$ are at
distance $2\dist(p,H)$, as in Remark~\ref{rem:rot}, but points on the two
rays are joined through the sector by a path shorter than the path through
$e$. By Proposition~\ref{prop:two} that distance is strictly smaller than
the price, so this space does not compute it. Accordingly the proof of
Theorem~\ref{thm:plane} does not rest on the distances between the two
copies of each point for the fixed controller alone: it uses
Lemma~\ref{lem:mono}, which compares the prices for different controllers.
\end{remark}

\subsection{What remains open}\label{sec:open}

\begin{conjecture}
For every spectral point, realized in its complete space of nonpositive
curvature \cite{OAE,OAR}, and every controller, the price per lane of a
hidden permutation between a data site $K$ and an output site $V$, after
the price of the controller is subtracted, is asymptotically $\log q$ times
the length of the shortest path from $K$ to $V$ through the set of points
where a copy of the permutation is free.
\end{conjecture}

The conjecture holds for a one-point controller at every spectral point
over every field (Theorem~\ref{thm:one}), for every controller at the
upper quantum functionals of non-crossing families
(Theorem~\ref{thm:tree}), and, given \cite{OAR}, for every finite
controller of positive diameter at the price of \cite{OAR} in the plane
(Theorem~\ref{thm:plane}).

In the plane, Theorem~\ref{thm:plane} settles wires. For a label $U$ of
dimension $D$ on a set $A$ on the first page and a set $B$ on the second,
the argument for the upper bound in Proposition~\ref{prop:diag} gives
\[
 t(U)\le\bigl(W(A\cup E_0)+W(B\cup E_0)-W(E_0)\bigr)\log D
\]
for every finite nonempty $E_0\subset H$, and
Proposition~\ref{prop:diag} gives $t(U)\ge W(A\cup B')\log D$ for every line
that separates $H$ from $A\cup B$. For a wire whose segment misses $H$ the
best upper bound and the best lower bound of this kind coincide, by the
proof of Theorem~\ref{thm:plane}. For labels on three points they need
not.

\begin{example}\label{ex:label}
Let $S=\{(0,0),(0,-1)\}$, $A=\{(-1,1),(1,1)\}$ and $B=\{(0,1)\}$. With
$E_0=\{(0,0)\}$ the upper bound is
$W(\{(-1,1),(1,1),(0,0)\})+1=2+\sqrt2\approx3.414$, and no other
choice of $E_0\subset H$ gives less. The horizontal axis gives the lower bound
$W(\{(-1,1),(1,1),(0,-1)\})=1+\sqrt5\approx3.236$. No other line gives
more: the mirror image of $(0,1)$ in a line that separates it from the
origin lies in the closed unit disc centred at the origin, and on this disc
the sum of the distances to the two points of $A$ is largest at $(0,-1)$.
So $t(U)/\log D$ lies between $3.236$ and $3.414$, and we do not know its
value. The two bounds are the values for two other controllers: if the
controller is reduced to the point $(0,0)$ the value is $2+\sqrt2$, by
Theorem~\ref{thm:one}, and if it is enlarged by two far points of the
horizontal axis the value is $1+\sqrt5$, by \emph{(O4)}.
\end{example}

\begin{remark}
The construction in the proof of Proposition~\ref{prop:two}, with several
families, also shows that $t$ is additive on products of wires between the
two copies of several points. We do not use this. We do not know whether
$t$ is additive on products of wires between arbitrary pairs of points.
\end{remark}

\section{Checks}\label{sec:checks}
The repository
\begin{center}
\url{https://github.com/giuliohome/hidden-permutation-hub}
\end{center}
and the ancillary files contain Python scripts without dependencies. They
are consistency checks in small cases, not proofs. Precisely:
\begin{itemize}
\item \emph{Lemma~\ref{lem:indep}.} For eight shapes with up to six boxes,
 the rank of the $d^2$ vectors is computed modulo a large prime, which
 certifies full rank over the rationals, and modulo $2$ and $3$. The
 identity $\Phi_{uu'}(w_{ij})=c_{ui}c_{u'j}$ is verified over the integers
 and $\det c=\pm1$ is computed exactly.
\item \emph{Lemma~\ref{lem:cut}, ranks.} The flattening ranks are computed
 by elimination modulo a large prime, for random role assignments that
 include sites with no label, on several hundred cuts with $n\le4$, and
 compared with the closed forms. Every case of the lemma occurs.
\item \emph{Lemma~\ref{lem:cut}, entropies.} In case (iv) the entropy is
 computed by enumeration for small $n$ and compared with the formula. In
 case (v) the second and third moments of the spectrum are verified
 exactly in nine cases. For larger $n$ the two formulas are evaluated and
 each is compared with the bound of the lemma.
\item \emph{Lemma~\ref{lem:span}.} The identity is verified on $3000$
 random trees with random role assignments.
\item \emph{Proposition~\ref{thm:exact}.} The identity
 $\sum_\lambda d_\lambda m_\lambda=q^n$ and the three flattening ranks are
 verified in small cases, over a large prime field and over $\F_q$.
\item \emph{Proposition~\ref{prop:two}.} The regularity of the bipartite
 graph of the matching step is verified for $d=2$, $L=4$ over $\F_2$ and
 all pairs of vectors.
\item \emph{Theorem~\ref{thm:plane} and Proposition~\ref{prop:diag}.} The
 plane geometry of the proofs is verified on $2000$ random controllers and
 pairs of points: the line $\ell$ keeps the hull on one closed side and
 $K$, $V$ strictly on the other, the mirror image of $V$ is at distance
 $\delta(K,V)$ from $K$, and no line separating the hull from $K$ and $V$
 gives a larger mirror distance; the configurations are those in which the
 segment from $K$ to $V$ misses the hull. The identity of half perimeters at the end
 of the proof of Proposition~\ref{prop:diag} is verified on $3000$ random
 pairs of sets. The statements \emph{(O1)}--\emph{(O5)} taken from
 \cite{OAR} are not checked.
\item \emph{Theorem~\ref{thm:plane}, formal verification.} The file
 \texttt{lean/PlanePrinciple.lean} of the repository (not among the
 ancillary files), checked with Lean~4 and Mathlib, proves
 Theorem~\ref{thm:plane} from four hypotheses on the normalized price
 $t/\log D$, stated as a structure: the lower bound $|K-V|$ given by the
 identity list, the upper bound through any point of $H$,
 Lemma~\ref{lem:mono}, and \emph{(O4)} for an arbitrary line, applied to
 $A=\{K\}$ and $B=\{V\}$. The conclusion is that $t/\log D$ is the minimum
 of $|K-h|+|h-V|$ over $h\in H$. The whole plane geometry of the proof is
 thus verified, including the minimizer, the first-order condition and the
 reflection; the four hypotheses, which are what we take from \cite{OAR},
 are not. The proof uses only the axioms \texttt{propext},
 \texttt{Classical.choice} and \texttt{Quot.sound}.
\item Table~\ref{tab:tripod} and Examples \ref{ex:open} and \ref{ex:label}
 are evaluated from the formulas. In Example~\ref{ex:label} the lower bound
 is also maximized numerically over the separating lines, and the upper
 bound is minimized over a grid of subsets of the hull.
\end{itemize}
The scripts do not evaluate any quantum functional or Euclidean price.

\end{document}